\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}{\mathbb E}
\newcommand{\den}{\operatorname{dens}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dd}{\mathbin{\dot\cup}}
\title{On a problem of Roth for a certain number of colours}
\author{Tomasz Kościuszko}
\begin{document}
\begin{abstract}
Colour $1,\dots,N$ with $k$ colours. Following a problem of Roth, we ask how many integers can fail to be the midpoint of two distinct integers of the same colour. We give a new upper bound which, when $k$ is a small power of $\log N$, improves on both the estimate of Erd\H{o}s, S\'ark\"ozy and S\'os and the estimate that follows from Raghavan's bound for three-term progressions. When the exceptional points are left uncoloured and occupy a tenth of the interval, we show that they contain an arithmetic progression of length $N^{\exp(-Ck)}$. In $\mathbb F_3^n$, if at least a tenth of the space is uncoloured, the uncoloured set contains an affine subspace of codimension $O(k\log\log(3k))$. If the coloured fraction is also at most $(\log(2k))^{-B}$ for a suitable absolute $B$, the codimension is $O(k)$, which is sharp up to a constant.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The problems}
Write $[N]=\{1,\dots,N\}$. Let $A_1,\dots,A_k\subseteq[N]$ be pairwise disjoint ``colour classes'' and let $R\subseteq[N]$. We say the \emph{midpoint condition} holds if no point of $R$ is the midpoint of two distinct points of the same colour:
\begin{equation}\label{eq:mid}
 x,y\in A_i,\quad r\in R,\quad x+y=2r \quad\Longrightarrow\quad x=y .
\end{equation}
\emph{Fully coloured problem.} Suppose $[N]=A_1\dd\cdots\dd A_k$. How large can $R$ be? In their solution of a problem of Roth, Erd\H{o}s, S\'ark\"ozy and S\'os \cite[Theorem~1(i)]{ess} showed that for $k\ge2$ and $M$ sufficiently large in terms of $k$, at most $3M^{1-2^{-(k+1)}}$ even integers up to $M$ fail to be a sum of two distinct positive integers of the same colour. In our interval this gives
\[
 |R|\ll N^{1-2^{-(k+1)}}.
\]
Indeed, extend the colouring to the positive integers and take $M=N+1$. Every representation of an even sum $2r\le N+1$ uses summands in $[N]$. Reflecting $[N]$ by $x\mapsto N+1-x$ gives the same estimate for the other half. Green's related Problem~25 asks for which $k$ every colouring of $[N]$ determines at least $N/10$ distinct sums of two distinct elements of the same colour \cite{green}.

\emph{Uncoloured midpoints} \cite{mid}. Here $[N]=R\dd A_1\dd\cdots\dd A_k$. Now $R$ can have positive density even for $k=1$ (take $A_1$ an interval), and the three-term-progression argument is unavailable. Following \cite{mid} one asks for a long arithmetic progression in $R$, or, in $\mathbb F_3^n$, a large affine subspace.

\subsection{Results}
Put $\alpha=|R|/N$; $c,C,\dots$ are positive absolute constants which may change between statements.

\begin{main}[Fully coloured interval]\label{thm:A}
Suppose $[N]=A_1\dd\cdots\dd A_k$, $R\neq\varnothing$ and \eqref{eq:mid} holds. Then
\[
 k^4\log^2(2/\alpha)\bigl(\log(2/\alpha)+\log k\bigr)\ \ge\ c\log N .
\]
\end{main}

\begin{cor}\label{cor:A}
In the setting of Theorem~\ref{thm:A} let $N$ be large. If $k\le c_0(\log N)^{1/4}(\log\log N)^{-3/4}$ then $|R|\le 2N\exp\{-c(\log N)^{1/3}k^{-4/3}\}$. If $|R|\ge N/10$ then $k\gg(\log N/\log\log N)^{1/4}$.
\end{cor}

\emph{Comparison.} Each $R\cap A_i$ is free of nontrivial three-term progressions by \eqref{eq:mid}. Summing Raghavan's bound \cite[Theorem~1.4]{rag} over the colours gives
\begin{equation}\label{eq:rag}
 |R|\le kN\exp\left\{-c\left(\frac{\log N}{\log\log N}\right)^{1/6}\right\}.
\end{equation}
Corollary~\ref{cor:A} gives a saving in $\log(N/|R|)$ of order $(\log N)^{1/3}k^{-4/3}$. For any fixed $\varepsilon>0$, this dominates both the Erd\H{o}s--S\'ark\"ozy--S\'os saving $2^{-(k+1)}\log N$ and the exponent in \eqref{eq:rag} when
\[
 k\ge (2/3+\varepsilon)\log_2\log N
 \qquad\text{and}\qquad
 k=o\bigl((\log N\,\log\log N)^{1/8}\bigr).
\]
In particular, this includes $k=\lfloor(\log N)^\kappa\rfloor$ for every fixed $0<\kappa\le1/8$. For fixed $k$ the Erd\H{o}s--S\'ark\"ozy--S\'os estimate is stronger. At density $1/10$, \eqref{eq:rag} already gives $k\ge\tfrac1{10}\exp\{c(\log N/\log\log N)^{1/6}\}$.

\begin{main}[Termination]\label{thm:B}
Suppose $[N]=R\dd A_1\dd\cdots\dd A_k$ satisfies \eqref{eq:mid}, $k\ge1$ and $|[N]\setminus R|\le(10k)^{-6}N$. Then $R$ contains an arithmetic progression of length at least $N^{C^{-k}}$.
\end{main}

\begin{main}[General density]\label{thm:C}
Suppose $[N]=R\dd A_1\dd\cdots\dd A_k$ satisfies \eqref{eq:mid}, $k\ge1$, $R\ne\varnothing$. If $\log N\ge Ck^{16}\log^2(2k)\log^3(2/\alpha)$, then $R$ contains an arithmetic progression of length at least $N^{C^{-k}/\log(2/\alpha)}$.
\end{main}

\begin{cor}\label{cor:C}
Suppose $[N]=R\dd A_1\dd\cdots\dd A_k$ satisfies \eqref{eq:mid}, $k\ge1$, $|R|\ge N/10$ and $N\ge11$. Then $R$ contains an arithmetic progression of length at least $N^{\exp(-Ck)}$.
\end{cor}

For $k<N$, \cite[Lemma~4]{mid} gives $N^{\exp(-O(k\log\log 2k))}$ under the hypothesis of Theorem~\ref{thm:B}, and \cite[Theorems~5 and~8]{mid} give exponents $\exp(-O(k\log 2k))$ and $\exp(-O(k\log\log 2k))$ for density $1/10$. For fixed $k$ and sufficiently large $N$, the construction of \cite[\S1]{mid} (colour multiples of $k$ distinct odd primes $p_i\in[N^{1/(k+1)},2N^{1/(k+1)}]$ by the least such prime dividing them and leave all other points uncoloured) has $|R|\ge N(1-kN^{-1/(k+1)})$ and shows that the exponent cannot exceed $1/(k+1)$: a progression in $R$ of length exceeding $\max p_i$ has difference divisible by $\prod p_i\ge N^{k/(k+1)}$. So the optimal exponent $c_k$ satisfies $e^{-Ck}\le c_k\le 1/(k+1)$; closing this gap is open.

\begin{main}[Ternary space]\label{thm:D}
Let $\mathbb F_3^n=R\dd A_1\dd\cdots\dd A_k$ with $k\ge1$ and $|R|\ge 3^n/10$. Suppose no two distinct points of one colour have their midpoint in $R$. Then $R$ contains an affine subspace of codimension $O(k\log\log(3k))$.

If the coloured fraction $1-|R|/3^n$ is at most $(\log(2k))^{-B}$ for a suitable absolute constant $B$, then $R$ contains an affine subspace of codimension $O(k)$.
\end{main}
At density $1/10$ this improves the $O(k^2)$ bound of \cite[Theorem~3]{mid}. The linear bound is sharp even for arbitrarily small coloured fractions (Remark~\ref{rem:ternary-sharp}). Whether it also holds at density $1/10$ remains open (Remark~\ref{rem:obstruction}).

\subsection{Ideas}
\emph{A rank-free increment.} The Bohr-set increment of \cite[Lemma~2]{mid} restricts a colour to one of $2^d$ parity classes of a rank-$d$ Bohr set (to guarantee that midpoints stay inside), losing a factor $2^{-d}$; this forced \cite{mid} to return to a progression at every step, at the cost $N\mapsto N^{1/4}$. In Lemma~\ref{lem:inc} we localise instead: we count midpoints of pairs from $A$ weighted by $\sqrt{W(x-z)W(y-z)}$, $W=\mu_{B'}*\mu_{B'}$, around many centres $z$. Pairs near $z$ have midpoints near $z$ automatically, the total weighted count is $\gg a^2$ by Cauchy--Schwarz, and a pigeonhole produces a centre near which $R$ either is already denser, or has a large Fourier coefficient. The relative gain is $\gg a$ (or $\gg a^3$ with no new frequency), independent of $d$. Iterating inside Bohr sets gives Theorems~\ref{thm:A} and~\ref{thm:C}.

\emph{Removing colours in batches.} In the termination step of \cite[Lemma~4]{mid} a colour $B$ has $|B+B|\le K|B|$ with $K\le 2k$, and a Bogolyubov--Ruzsa progression in $2B-2B$ yields a progression missing $B$, at cost $n\mapsto n^{1/\log^{O(1)}k}$ per colour. We observe that $\sum_i K_i^{-1}\gg1$, so if a colour has doubling $\approx2^j$ then $\gg2^j/(j+1)^2$ colours have comparable doubling; a random-translation argument finds one common difference for all their Bogolyubov--Ruzsa progressions, removing $m$ colours at cost $n\mapsto n^{C^{-m}}$. In $\mathbb F_3^n$ the analogous batching uses overlaps of the sumsets $A_i+A_i$ inside the small set $-H$.

\emph{Density decrements in ternary space.} In $\mathbb F_3^n$ a restriction of codimension $c$ is affordable if it lowers the coloured density by a relative $\gg c\log(2k)/k$; the hyperplane increment of \cite[Lemma~1]{mid} misses this by a factor $\log 2k$. For a colour of small additive energy, almost-periodicity gives a large union of cosets on which the coloured density is at least $1/2$. For a colour of large energy, the Balog--Szemer\'edi--Gowers theorem and Marton's conjecture \cite{ggmt} give a dense subset on one coset. Its sums with the rest of the colour then give either a density decrement or a bound of $(\log(2k))^{O(1)}$ on doubling, which allows us to remove colours in batches.

\section{Notation and tools}\label{sec:tools}
For finite nonempty $X$ put $\den_XE=|X\cap E|/|X|$, $\mu_X=\one_X/|X|$. Convolutions $f*g(x)=\sum_yf(y)g(x-y)$ and norms use counting measure; $\widehat f(\gamma)=\sum_xf(x)\overline{\gamma(x)}$, so $\sum_\gamma|\widehat f(\gamma)|^2=|G|\|f\|_2^2$. The additive energy $E(A)$ is the number of $(x_1,x_2,x_3,x_4)\in A^4$ with $x_1+x_2=x_3+x_4$.

\emph{Bohr sets.} Let $G$ be cyclic of odd order, $\Gamma\subseteq\widehat G$, $0<w\le1/2$, $\gamma(x)=e^{2\pi i\theta_\gamma(x)}$,
$B=B(\Gamma,w)=\{x:\|\theta_\gamma(x)\|_{\T}\le w\ \forall\gamma\in\Gamma\}$, $B_t=B(\Gamma,tw)$, rank $d=|\Gamma|$. Standard facts \cite[\S4.4]{tv}:
(B1) $|B|\ge(w/2)^d|G|$;
(B2) $B$ is \emph{regular} if $|B_{1+u}|=(1+O(d|u|))|B|$ for $|u|\le c/d$, and for any $w$ some $w'\in[w/2,w]$ gives a regular $B(\Gamma,w')$;
(B3) if $B$ is regular and $z\in B_u$, $0\le u\le c/d$, then $\|\mu_B(\cdot-z)-\mu_B\|_1\ll du$.
Doubling is a bijection of $G$ and $2\cdot B\subseteq B_2$.

\begin{theorem}[Pl\"unnecke--Ruzsa {\cite[\S6.5]{tv}}]\label{thm:plu}
If $|A+A|\le K|A|$ then $|mA-nA|\le K^{m+n}|A|$.
\end{theorem}
\begin{theorem}[Ruzsa triangle inequality {\cite[Lemma~2.6]{tv}}]\label{thm:tri}
$|X-Z||Y|\le|X-Y||Y-Z|$.
\end{theorem}
\begin{theorem}[Sanders {\cite[Theorem~1.1]{sanders}}]\label{thm:sanders}
Let $A$ be a finite nonempty subset of an abelian group with $|A+A|\le K|A|$. Then $2A-2A$ contains a coset progression $H_0+Q$, where $H_0$ is a finite subgroup and $Q=\{\sum_{h\le r}u_hg_h:|u_h|\le L_h\}$, with $r\le D$ and $|H_0+Q|\ge e^{-D}|A|$, where $D\le C_S\log^{C_S}(2K)$. In $\Z$, $H_0=\{0\}$. In $\mathbb F_3^n$, since $0\in Q$ and $|H_0+Q|\le3^r|H_0|$, we get a subspace
\begin{equation}\label{eq:ternary-subgroup}
 V=H_0\subseteq 2A-2A,\qquad |V|\ge \exp\bigl(-C_1(1+\log K)^{C_1}\bigr)|A|.
\end{equation}
\end{theorem}
The affine span of a nonempty $A\subseteq\mathbb F_3^n$ with $|A+A|\le K|A|$ has size at most $3^{C_0K}|A|$. This follows from Even-Zohar and Lovett \cite[Theorem~3]{ezl} with $p=3$, using $\max\{K,8\}$ as the doubling bound.

We also use the hyperplane increment of \cite[Lemma~1]{mid}. If $n\ge1$, $A,R\subseteq\mathbb F_3^n$, $|A|\ge\beta3^n$ and $x+y=2r$ has no solutions with $x,y\in A$ and $r\in R$, then some affine hyperplane $P$ has $\den_PR\ge(1+\beta/2)|R|/3^n$.

\begin{theorem}[Balog--Szemer\'edi--Gowers {\cite[Theorem~2.31]{tv}}]\label{thm:bsg}
There is an absolute $C_G\ge1$ such that if $A$ is a finite subset of an abelian group and $E(A)\ge|A|^3/K$, $K\ge2$, then some $A'\subseteq A$ has $|A'|\ge K^{-C_G}|A|$ and $|A'+A'|\le K^{C_G}|A'|$.
\end{theorem}
Indeed, apply \cite[Theorem~2.31(i),(v)]{tv} with both inputs equal to $A$. It gives a $K^{O(1)}$-approximate group $H$ with $|H|\ge K^{-O(1)}|A|$ and a translate $x+H$ on which $A'=A\cap(x+H)$ has size at least $K^{-O(1)}|H|$. Then $|A'+A'|\le|H+H|\le K^{O(1)}|H|$.

\begin{theorem}[Gowers--Green--Manners--Tao {\cite[Theorem~1.1]{ggmt}}]\label{thm:ggmt}
If $A\subseteq\mathbb F_3^n$ is nonempty and $|A+A|\le K|A|$, then $A$ is covered by at most $(2K)^{C_M}$ cosets of a subspace $V$ with $|V|\le|A|$.
\end{theorem}

\begin{prop}[$L^\infty$ almost-periodicity]\label{prop:ap}
Let $G=\mathbb F_3^m$, let $A\subseteq G$ have density $a>0$ and let $\Psi\subseteq G$. Then there is a subspace $V\le G$ of codimension $O(\log^4(2/a))$ such that
\[
 \bigl|\mu_A*\mu_A*\one_\Psi(x+v)-\mu_A*\mu_A*\one_\Psi(x)\bigr|\le\tfrac18\qquad(x\in G,\ v\in V).
\]
\end{prop}
\begin{proof}
Apply Schoen and Sisask \cite[Theorem~3.2]{ss} in $\mathbb F_3^m$ with $M=A$, $L=\Psi$, density parameter $\alpha=a$ and $\varepsilon=1/8$. Their density hypothesis concerns only $A$ and $M$. The codimension is at most $C\varepsilon^{-2}\log^2(2/(\varepsilon a))\log^2(2/a)=O(\log^4(2/a))$. Their uniform translation error for $\one_A*\one_M*\one_L$ is at most $\varepsilon|A||M|$. Dividing by $|A|^2$ gives the claim.
\end{proof}

\section{A local density increment}\label{sec:inc}
\begin{lemma}\label{lem:inc}
Let $G$ be cyclic of odd order and $X=t+B(\Gamma,w)$ a translate of a regular Bohr set of rank $d\ge1$. Let $A,R\subseteq X$ have densities $a,\alpha>0$ in $X$ and suppose
\begin{equation}\label{eq:hyp}
 x,y\in A,\ r\in R,\ x+y=2r\ \text{in }G\ \Longrightarrow\ x=y.
\end{equation}
Let $B'=B_\epsilon$ be regular with $\epsilon\in[h/2,h]$, $h=c_0\alpha a^3/d$. If $A\cap R\ne\varnothing$ assume also $|B'|\ge40a^{-3}$. Then there is a translate $Y\subseteq X$ of a regular Bohr set of width at least $w(c\alpha a/d)^{8}$ with one of the following two properties.
\begin{align}
 \rk Y&=d,     &\den_YR&\ge\alpha(1+a^3/1000),\ \text{or}\label{eq:weak}\\
 \rk Y&\le d+1,&\den_YR&\ge\alpha(1+a/40).\label{eq:strong}
\end{align}
\end{lemma}
\begin{proof}
Let $c_0$ be small. Choose $T=B'_\sigma$ regular, $\sigma\in[c_0a^4/(2d),c_0a^4/d]$. Put $W=\mu_{B'}*\mu_{B'}$, $\omega=\sqrt W$ (symmetric, $\|\omega\|_2=1$), and for $z\in G$
\[
 F_z=\one_A\,\omega(\cdot-z),\quad b_z=\|F_z\|_2^2=\sum_{x\in A}W(x-z),\quad M_z=\av_{s\in T}(F_z*F_z)(2z+2s).
\]
Then $0\le M_z\le b_z\le1$ (Cauchy--Schwarz) and $\sum_zb_z=|A|$.

\emph{Step 1: $\sum_zM_z\ge0.9a^2|X|$.} Fix $s\in T$. A pair $x,y\in A$ contributes to $(F_z*F_z)(2z+2s)$ only for $z=(x+y)/2-s$, with weight $\omega(v+s)\omega(v-s)$, $v=(x-y)/2$ (as $x-z=v+s$, $y-z=-(v-s)$). For fixed $x$, by the triangle inequality, Cauchy--Schwarz, $|\sqrt p-\sqrt q|^2\le|p-q|$ and (B3),
\[
\sum_v|\omega(v+s)\omega(v-s)-\omega(v)^2|\le\sum_\pm\|\omega(\cdot\pm s)-\omega\|_2\le2\|\mu_{B'}(\cdot+s)-\mu_{B'}\|_1^{1/2}\ll\sqrt{d\sigma},
\]
so replacing the weight by $W(v)$ costs $O(|A|\sqrt{d\sigma})=O(\sqrt{c_0}a^3|X|)$. With $D=2\cdot B'$, $W((x-y)/2)=\mu_D*\mu_D(x-y)$, and
$\sum_{x,y\in A}\mu_D*\mu_D(x-y)=\|\one_A*\mu_D\|_2^2\ge|A|^2/|t+B_{1+2\epsilon}|\ge(1-O(d\epsilon))a^2|X|$,
as $\one_A*\mu_D$ has mass $|A|$ and support in $t+B_{1+2\epsilon}$. Average over $s\in T$.

\emph{Step 2: a good centre.} Let $X^-=t+B_{1-3\epsilon}$. If $b_z>0$ then $z\in t+B_{1+2\epsilon}$, so centres outside $X^-$ contribute $O(d\epsilon)|X|=O(c_0a^3)|X|$ to $\sum M_z$; centres with $M_z<ab_z/2$ contribute $\le a^2|X|/2$; centres in $X^-$ with $b_z<a^2/10$ contribute $\le a^2|X|/10$. As $M_z\le1$, at least $a^2|X|/4$ centres $z\in X^-$ satisfy
\begin{equation}\label{eq:good}
 M_z\ge ab_z/2,\qquad b_z\ge a^2/10.
\end{equation}
For $z\in X^-$, $z+T\subseteq X$; let $\alpha_z=\den_{z+T}R$, $\eta=a^3/1000$. If some $\alpha_z>\alpha(1+\eta)$ we have \eqref{eq:weak} with $Y=z+T$. Otherwise, since each $r\in R\cap(t+B_{1-4\epsilon})$ lies in $z+T$ for $|T|$ centres $z\in X^-$, $\sum_{z\in X^-}\alpha_z\ge(\alpha-O(d\epsilon))|X|$, so $\sum_{z\in X^-}(\alpha(1+\eta)-\alpha_z)\le(\alpha\eta+O(d\epsilon))|X|$ with nonnegative summands, and the number of $z\in X^-$ with $\alpha_z<\alpha(1-a/100)$ is at most $100(\alpha\eta+O(d\epsilon))|X|/(\alpha a)=(a^2/10+O(c_0a^2))|X|<a^2|X|/4$. Fix $z\in X^-$ with \eqref{eq:good} and $\alpha_z\ge\alpha(1-a/100)$.

\emph{Step 3.} Let $U=z+T$, $f=(\one_R-\alpha_z)\one_U$. By definition $\sum_{u\in U}(F_z*F_z)(2u)=|T|M_z$. For $u\in R\cap U$, by \eqref{eq:hyp} $(F_z*F_z)(2u)=F_z(u)^2$, which is $0$ if $A\cap R=\varnothing$ and otherwise $\le\|W\|_\infty\le1/|B'|\le a^3/40\le M_z/2$ (by \eqref{eq:good}, $M_z\ge a^3/20$); as $|R\cap U|=\alpha_z|T|$,
$|\sum_uf(u)(F_z*F_z)(2u)|\ge\alpha_z|T|M_z/2\ge\alpha_z|T|ab_z/4$.
By Fourier inversion the sum equals $|G|^{-1}\sum_\gamma\widehat{F_z}(\gamma)^2\widehat f(\gamma^{-2})$; $\widehat f(1)=0$, $\gamma^{-2}=1$ only for $\gamma=1$, and $|G|^{-1}\sum|\widehat{F_z}|^2=b_z$, so some $\chi=\gamma^{-2}\ne1$ has $|\widehat f(\chi)|\ge\alpha_z|T|a/4$.

\emph{Step 4.} Let $\nu=c_2\alpha a/d$ and let $V$ be a regular Bohr set with frequencies $\Gamma\cup\{\chi\}$ and width in $[\nu w_T/2,\nu w_T]$, $w_T$ the width of $T$. Then $V\subseteq T_\nu$, $|1-\chi|\le a/100$ on $V$, and $g=f*\mu_V$ has $\sum g=0$, $\|g\|_1\ge|\widehat f(\chi)||\widehat{\mu_V}(\chi)|\ge\alpha_z|T|a/5$; so $g^+$ has mass $\ge\alpha_z|T|a/10$. As $|g|\le1$ is supported in $z+T_{1+\nu}$, its mass outside $z+T_{1-\nu}$ is $O(d\nu)|T|\le\alpha_z|T|a/40$. So some $x\in z+T_{1-\nu}$ has $g(x)\ge\frac3{40}\alpha_za$; then $x+V\subseteq U$ and $\den_{x+V}R=\alpha_z+g(x)\ge\alpha(1-\frac a{100})(1+\frac {3a}{40})\ge\alpha(1+\frac a{40})$. The width of $Y=x+V$ is $\ge w\epsilon\sigma\nu/2\ge w(c\alpha a/d)^8$.
\end{proof}

\section{The fully coloured interval}\label{sec:A}
\begin{lemma}\label{lem:init}
Let $N\ge2$, $G=\Z/(2N+1)\Z$, $R\subseteq[N]$ nonempty. There is an interval $X_0\subseteq[N]$ of odd length $n\in\{N-1,N\}$ with $\den_{X_0}R\ge\alpha/2$ whose image in $G$ is a translate of a regular rank-one Bohr set of width $\ge1/12$. For $x,y,r\in[N]$, $x+y\equiv2r\pmod{2N+1}$ iff $x+y=2r$.
\end{lemma}
\begin{proof}
If $N$ is even delete the endpoint losing fewer points of $R$ (one not in $R$ if $|R|=1$). With $\gamma(x)=e^{2\pi ix/(2N+1)}$, $B(\{\gamma\},n/(2(2N+1)))=\{|x|\le(n-1)/2\}$; dilating the width by $1+u$ changes nothing if $|u|n<1$ and otherwise changes at most $2|u|n$ points. The last claim holds as $x+y,2r\in[2,2N]$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $N\ge2$, $L=\log(2/\alpha)$. Starting from $X_0$, given $X_j$ let $A$ be the largest $A_i\cap X_j$ (density $a\ge1/k$) and $B'$ the set of Lemma~\ref{lem:inc} for $(X_j,A,R\cap X_j)$. If $|B'|<40a^{-3}$ stop; otherwise put $X_{j+1}=Y$. The density of $R$ starts $\ge\alpha/2$, is $\le1$, and is multiplied by $\ge1+1/(40k)$ at strong steps and $\ge1+1/(1000k^3)$ at weak ones: there are $O(kL)$ strong and $O(k^3L)$ weak steps. So the rank stays $d\ll kL$ and each step (including the last passage to $B'$) shrinks the width by a factor $\exp(-O(L+\log k))$. For the final $B'$ of width $w'$, by (B1),
\[
40k^3>|B'|\ge(2N+1)(w'/2)^d\ge N\exp\{-Ck^4L^2(L+\log k)\},
\]
and $\log(40k^3)$ is absorbed into the exponent as $L\ge\log2$.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:A}]
In the stated range $\log k\le\frac14\log\log N$, so $2k^4\log^3k<c\log N$ for small $c_0$; hence Theorem~\ref{thm:A} forces $L\ge\log k$ and $2k^4L^3\ge c\log N$. If $\alpha\ge1/10$, Theorem~\ref{thm:A} gives $k^4\log(2k)\gg\log N$.
\end{proof}

\section{Termination: proof of Theorem~\ref{thm:B}}\label{sec:B}
Here $[n]=R\dd A_1\dd\cdots\dd A_k$ satisfies \eqref{eq:mid}, $H=[n]\setminus R$. Affine reparametrisation of a progression preserves \eqref{eq:mid}.
\begin{lemma}\label{lem:stage}
There are $C_0,C_2>1$ such that if some colour is nonempty, $\rho_{\rm in}:=\den_{[n]}H\le2(10k)^{-6}$ and $\log n\ge(C_0k)^{C_0}$, then there are $m\ge1$, at most the number of nonempty colours, and a progression $P'\subseteq[n]$ of length $\ge n^{C_2^{-m}}$ such that either (i) $P'\subseteq R$, or (ii) $P'$ misses at least $m$ nonempty colours and $\den_{P'}H\le(1+\frac1{100k})\rho_{\rm in}$.
\end{lemma}
\begin{proof}
\emph{Step 1 (parity descent, as in \cite[Lemma~4]{mid}).} While a parity class of the current interval has complement density below $(1-\frac1{400k})\rho$, pass to it and rescale; at most $1000k$ times. We reach $[M]$, $M\ge2^{-1000k}n-1\ge\sqrt n$, with density $\rho\le\rho_{\rm in}$. If $\rho=0$ we have (i) with $m=1$ (take $C_2\ge2$). Else let $J$ be the parity class with larger complement density $\rho_J\ge\rho$ and $J'$ the other; $|J|\ge M/3$. We claim
\begin{equation}\label{eq:rhoJ}
 \rho_J/(1-\tfrac1{400k})\le(1+\tfrac1{100k})\rho_{\rm in}.
\end{equation}
If all passages were used, $\rho\le e^{-5/2}\rho_{\rm in}$ and $\rho_J\le3\rho$. Otherwise $\rho_J|J|\le\rho M-(1-\frac1{400k})\rho|J'|$ and $|J'|\le2|J|$ give $\rho_J\le(1+\frac1{200k})\rho$, and $(1+2x)/(1-x)\le1+4x$ for $0\le x\le1/400$.

\emph{Step 2 (a batch).} Let $B_i=A_i\cap J$, $b_i=|B_i|>0$, $K_i=\rho M/b_i$. Midpoints of pairs from $B_i$ are integers in $H\cap[M]$ by \eqref{eq:mid} (a point is its own midpoint and $A_i\subseteq H$), so $|B_i+B_i|\le\rho M=K_ib_i$, and $\sum_iK_i^{-1}=\rho_J|J|/(\rho M)\ge0.49$. Indices with $K_i>4k$ contribute $\le1/4$. Binning the rest by $2^j\le K_i<2^{j+1}$ and using $\sum_j\frac1{(j+1)(j+2)}=1$, some bin $\mathcal I$ has $\sum_{\mathcal I}K_i^{-1}\ge0.24/((j+1)(j+2))$, so $m:=|\mathcal I|$ satisfies
\begin{equation}\label{eq:batch}
 m\ge0.24\cdot2^j/((j+1)(j+2)),\quad m\ge1,\quad K_i\le4k\ (i\in\mathcal I).
\end{equation}

\emph{Step 3 (sparse case).} If $\rho<M^{-1/(2m)}$, the $\rho M\ge1$ points of $H$ leave a run in $R$ of length $\ge(1-\rho)M/(\rho M+1)\ge1/(4\rho)>M^{1/(2m)}/4$: case (i). Assume $\rho^m\ge M^{-1/2}$.

\emph{Step 4 (common difference).} Let $D=\lceil C(j+1)^C\rceil$ be such that Theorem~\ref{thm:sanders} gives, for $i\in\mathcal I$, $Q_i=\{\sum_{h\le D}u_hg_{ih}:|u_h|\le L_{ih}\}\subseteq2B_i-2B_i$ with $|Q_i|\ge e^{-D}b_i$, and $e^D\ge K_i$ (zero side lengths allowed). Put $d=mD$. For $\ell\ge1$ let $S_i$ be $Q_i$ with $L_{ih}$ replaced by $\lfloor L_{ih}/(2\ell)\rfloor$. Then $Q_i$ is covered by $(C\ell)^D$ translates of $S_i$, and $uq\in Q_i$ for $q\in S_i-S_i$, $1\le u\le\ell$. Translate the $S_i$ independently uniformly in $\Z/p\Z$, $p=8M+1$ (each $S_i\subseteq(-2M,2M)$ embeds). The expected size of the intersection is
\[
p^{1-m}\prod_{i\in\mathcal I}|S_i|\ge(9M)^{1-m}\prod_{i}\frac{\rho M}{e^DK_i(C\ell)^D}\ge M\rho^m(C_1\ell)^{-d}\ge M^{1/2}(C_1\ell)^{-d},
\]
$C_1=9e^2C$. With $\ell=\lfloor M^{1/(2d)}/(2C_1)\rfloor$ this is $\ge 2^d>1$, so for some choice two distinct residues lie in all translates and their difference is a nonzero residue in every $S_i-S_i$; as $S_i-S_i\subseteq(-4M,4M)$ embeds in $\Z/p\Z$, it is a single integer, which by symmetry we take to be $q>0$. Thus
\begin{equation}\label{eq:q}
 \{q,2q,\dots,\ell q\}\subseteq\bigcap_{i\in\mathcal I}(2B_i-2B_i),\quad q\ \text{even},\quad\ell q<2M,
\end{equation}
($B_i$ lies in one parity class, so $2B_i-2B_i$ consists of even integers).

\emph{Step 5.} Let $\ell'=\lfloor\ell/(10^5k)\rfloor$, $P=\{uq:1\le u\le\ell'\}$. For $t\in J$, $t+P\subseteq J$ unless $t>M-\ell'q$ (at most $M/(10^5k)+1$ values). If $t+P$ meets $B_i$ then $t\in B_i-P\subseteq3B_i-2B_i$, of size $\le K_i^5b_i=K_i^4\rho M$ (Theorem~\ref{thm:plu}); summing, $\sum_{\mathcal I}|B_i-P|\le k(4k)^42(10k)^{-6}M\le0.000512M/k$. As $|J|/(400k)\ge M/(1200k)$ and $M\ge\sqrt n$ is large, fewer than $|J|/(400k)$ values $t\in J$ are bad, and averaging $\den_{t+P}H$ over good $t$ gives one with $\den_{t+P}H\le\rho_J/(1-\frac1{400k})$; use \eqref{eq:rhoJ}. Put $P'=t+P\subseteq J$; it misses $A_i\cap J=B_i$ for $i\in\mathcal I$.

\emph{Lengths.} $d\le Ck(1+\log2k)^C$, so for large $C_0$, $\ell\ge1$ and $\ell'\ge M^{1/(3d)}\ge n^{1/(6d)}$, also in Step 3. By \eqref{eq:batch}, $\log(6mD)\ll1+\log m+\log(j+1)\ll m$, so $6d\le C_2^m$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Choose $C\ge C_2$ with $(C_2/C)^k(C_0k)^{C_0}\le\log2$ for all $k$. Start with $P_0=[N]$. Given $P_s$ of length $n_s$ and complement density $\le(1+\frac1{100k})^s(10k)^{-6}$: stop if no colour meets $P_s$ or $\log n_s<(C_0k)^{C_0}$; else apply Lemma~\ref{lem:stage}, stopping in case (i) and putting $P_{s+1}=P'$ in case (ii). The $m$'s sum to at most $k$, so there are at most $k$ stages, the density stays $\le2(10k)^{-6}$, and $n_s\ge N^{C_2^{-r}}$ with $r\le k$. If we end inside $R$ the length is $\ge N^{C_2^{-k}}$. If we end with $\log n_s<(C_0k)^{C_0}$ then $C^{-k}\log N\le\log2$, and $R$ contains two points (if $N\ge3$ since $|R|>1$; for $N\le2$ the hypothesis forces $R=[N]$).
\end{proof}

\section{Proof of Theorem~\ref{thm:C} and Corollary~\ref{cor:C}}\label{sec:C}
Let $\delta=(10k)^{-6}/2$, $L=\log(2/\alpha)$, $G=\Z/(2N+1)\Z$, $X_0$ as in Lemma~\ref{lem:init}, $H=[N]\setminus R$.

\emph{Bohr iteration.} Given a translate $X_j\subseteq X_0$ of a regular Bohr set with $\kappa_j=\den_{X_j}H>\delta$, the largest colour has density $a\ge\kappa_j/k$ and is disjoint from $R$, so Lemma~\ref{lem:inc} applies without size condition. Let $\alpha_j=1-\kappa_j\ge\alpha/2$. While $\alpha_j<1/2$, $a\ge1/(2k)$: $O(kL)$ strong and $O(k^3L)$ weak steps. Once $\alpha_j\ge1/2$, a strong step gives $\kappa_{j+1}\le\kappa_j(1-1/(80k))$. There are $O(k\log(2k))$ such steps before $\kappa_j\le\delta$. A weak step decreases $\kappa_j$ by at least $\kappa_j^3/(2000k^3)$. While $u<\kappa_j\le2u$, there are therefore at most $1+2000k^3/u^2$ weak steps, including the step that may leave this range. Summing over $u=2^h\delta$ with $h\ge0$ and $u<1/2$ gives $O(k^3/\delta^2)=O(k^{15})$ weak steps in this phase.

Throughout $a\ge\delta/k$, so with $\Lambda=L+\log2k$ each step shrinks the width by $\exp(-O(\Lambda))$ and we end at $t+B$, $B=B(\Gamma,w)$ regular, $\den_{t+B}H\le\delta$,
\begin{equation}\label{eq:dw}
 d=|\Gamma|\le C_5k\Lambda,\qquad\log(1/w)\le C_5(k^3L+k^{15})\Lambda .
\end{equation}

\emph{Extraction.} Since $\Lambda\ll L\log(2k)$ and $L\ge\log2$, \eqref{eq:dw} gives $d(\log(1/w)+\log(2d/c)+5)\ll k^{16}L^3\log^2(2k)$. Thus the hypothesis gives $\log N\ge4d(\log(1/w)+\log(2d/c))+20d$. Let $H_0=\lfloor N^{1/(2d)}\rfloor$, $h=\lfloor N^{1/(4d)}\rfloor\ge N^{1/(5d)}$. By pigeonhole among $(\theta_\gamma(u))_\gamma$, $0\le u\le H_0^d$, there is $1\le q\le\sqrt N$ with $\|\theta_\gamma(q)\|\le1/H_0$ for all $\gamma\in\Gamma$. Then $P=\{0,q,\dots,(h-1)q\}\subseteq B_{c/d}$ since $h/H_0\le cw/d$. For $x\in t+B_{1-c/d}$ (at least $|B|/2$ points) $x+P\subseteq t+B$, and $\sum_x|(x+P)\cap H|\le h\delta|B|$, so some $x$ has $\den_{x+P}H\le2\delta=(10k)^{-6}$. Elements of $[N]$ whose residues differ by $q\le\sqrt N$ differ by $q$, so $x+P$ is a genuine progression in $[N]$.

\emph{Conclusion.} Theorem~\ref{thm:B} applied to $x+P$ gives length $\ge h^{C_B^{-k}}\ge N^{C_B^{-k}/(5d)}$ and $5d\le C_7^kL$. \qed

\begin{proof}[Proof of Corollary~\ref{cor:C}]
If $\log N\ge Ck^{16}\log^2(2k)\log^320$ use Theorem~\ref{thm:C}. Otherwise choose $C'$ with $e^{-C'k}Ck^{16}\log^2(2k)\log^320\le\log2$; then $N^{\exp(-C'k)}\le2$ and $R$ has two points as $N\ge11$.
\end{proof}

\section{The ternary space: proof of Theorem~\ref{thm:D}}\label{sec:ternary}
On an affine subspace choose an origin; $G$ is its direction space, $M=|G|$, $H=G\setminus R$, $\rho=|H|/M$, and the midpoint of $x,y$ is $-x-y$. For the restricted colours,
\begin{equation}\label{eq:ternary-sums}
 A_i\subseteq-(A_i+A_i)\subseteq H,
\end{equation}
and this persists under affine restriction. The number $k$ always denotes the original number of colours; colours may become empty. A colour is \emph{large} if $a_i=|A_i|/M\ge\rho/(2k)$; large colours cover at least half of $H$, are nonempty if $\rho>0$, and satisfy $|A_i+A_i|\le|H|\le2k|A_i|$.

\subsection{Three elementary lemmas}
\begin{lemma}[Avoiding a set]\label{lem:avoid}
Let $W\le G$ and let $T\ne G$ be a union of cosets of $W$, of density $u$. Then some coset of $W$ disjoint from $T$ has $H$-density at most $|H\setminus T|/(M-|T|)\le\rho/(1-u)$. If $T=F$ is a single coset, then some affine hyperplane of $G$ disjoint from $F$ has $H$-density at most $|H\setminus F|/(M-|F|)$.
\end{lemma}
\begin{proof}
The first claim is averaging. For the second, in the quotient $Q=G/W\ne0$ the stabiliser of the point $F$ in the affine group is transitive on $Q\setminus\{F\}$, so every other point lies in the same number of affine hyperplanes of $Q$ missing $F$; hence the average $H$-density of their preimages is the $H$-density of $G\setminus F$.
\end{proof}
\begin{lemma}\label{lem:ternary-cover}
Let $T$ be a union of $t\ge1$ cosets of $V\le G$ with $|T|\le|G|/(100k)$. Then some subspace $W\supseteq V$ of codimension $\le\lceil\log_3(100kt)\rceil$ has at most a fraction $1/(100k)$ of its cosets meeting $T$.
\end{lemma}
\begin{proof}
If $V$ has such codimension take $W=V$; otherwise extend $V$ to codimension $\lceil\log_3(100kt)\rceil$: at most $t$ of its $\ge100kt$ cosets meet $T$.
\end{proof}
\begin{lemma}[Crude bound]\label{lem:crude}
If $\rho\le9/10$ in $\mathbb F_3^n$, then $R$ contains an affine subspace of codimension $O(k^2)$.
\end{lemma}
\begin{proof}
This is the argument of \cite[Theorem~3]{mid}; we include it to be self-contained. Let $\rho_*=3^{-C_0k}/(200k)$. While $\rho>\rho_*$, the largest colour has density $\ge\rho/k$ and \cite[Lemma~1]{mid} (applicable by \eqref{eq:ternary-sums}) gives a hyperplane on which the $R$-density is $\ge(1-\rho)(1+\rho/(2k))$; as $1-\rho\ge1/10$ the new complement density is $\le\rho(1-\frac1{20k})$. After $O(k\log(1/\rho_*))=O(k^2)$ steps, $\rho\le\rho_*$. Now repeat while $\rho>0$: the largest colour $A$ has $|A+A|\le|H|\le k|A|$, so its affine span $F$ has density $\le3^{C_0k}\rho$ \cite{ezl}; if $\rho\le2\rho_*$ this is $\le1/(100k)$ and Lemma~\ref{lem:avoid} gives a hyperplane missing $A$ with complement density $\le\rho(1-\frac1{100k})^{-1}$. This happens at most $k$ times, and $(1-\frac1{100k})^{-k}<2$, so $\rho\le2\rho_*$ throughout.
\end{proof}

\subsection{Removing the last colours}
\begin{lemma}\label{lem:ternary-sparse}
If the coloured fraction satisfies $\rho\le(10k)^{-6}$, then $R$ contains an affine subspace of codimension $O(k)$.
\end{lemma}
\begin{proof}
For $k$ below an absolute constant use Lemma~\ref{lem:crude}. Let $k$ be large. Stop if $\rho=0$. For large colours put $S_i=A_i+A_i\subseteq-H$, $K_i=|S_i|/|A_i|\le2k$. Every step below removes a nonempty colour and multiplies $\rho$ by at most $\lambda=(1-\frac1{100k})^{-1}$; as $\lambda^k<2$, $\rho\le2(10k)^{-6}$ throughout.

\emph{(a) Small doubling.} Fix $c_0$ with $3^{C_0c_0\log k}\le k$. If a large colour has $K_i\le c_0\log k$, its affine span $F$ has density $\le ka_i\le k\rho\le1/(100k)$ \cite{ezl}, and Lemma~\ref{lem:avoid} gives a hyperplane missing $A_i$ with $H$-density $\le\lambda\rho$. Cost: codimension $1$.

\emph{(b) Large doubling, $\rho>k^{-12}$.} Otherwise, if $\rho>k^{-12}$ and a large colour has $K_i>k^{1/4}$, take $V$ from \eqref{eq:ternary-subgroup} for $A_i$ and $T=-S_i+V\supseteq-S_i\supseteq A_i$. By Theorem~\ref{thm:plu}, $|T|\le|4A_i-2A_i|\le K_i^6|A_i|\le(2k)^5\rho M\le M/(100k)$, and $T$ consists of $\le K_i^6\exp(C_1(1+\log K_i)^{C_1})$ cosets of $V$. Lemma~\ref{lem:ternary-cover} gives $W$ of codimension $O(\log^{C_2}k)$. Let $T'\supseteq T$ be the union of the $W$-cosets meeting $T$, of density $\le1/(100k)$; since $-S_i\subseteq H\cap T'$, Lemma~\ref{lem:avoid} gives a $W$-coset disjoint from $T'$, hence from $A_i$, with
\begin{equation}\label{eq:ternary-drop}
 H\text{-density}\le\lambda(\rho-K_ia_i)\le\rho(1-ck^{-3/4}),
\end{equation}
as $K_ia_i\ge k^{-3/4}\rho/2$ and $\lambda=1+O(1/k)$.

\emph{(c) Batch.} Otherwise all large colours have $K_i>c_0\log k$, and either $\rho\le k^{-12}$ or all have $K_i\le k^{1/4}$. Bin large indices by $K\le K_i<2K$, $K=2^jc_0\log k$, $j\ge0$; as $\sum_j(j+1)^{-2}<2$, some bin $I$ has $\sum_Ia_i\ge\rho/(4(j+1)^2)$, so $\Sigma:=\sum_I|S_i|\ge K|H|/(4(j+1)^2)$. Cauchy--Schwarz on $-H$ gives $\sum_{i,l\in I}|S_i\cap S_l|\ge\Sigma^2/|H|$, hence for some $i\in I$, $\sum_{l\in I}|S_i\cap S_l|/|S_i|\ge\Sigma/|H|$. Let $J=\{l\in I:|S_i\cap S_l|\ge|S_i|/(2k)\}$; discarded terms sum to $\le1/2$ and retained terms are $\le1$, so, as $2^j/(j+1)^2\ge4/9$ and $k$ is large,
\begin{equation}\label{eq:ternary-batch}
 m=|J|\ge\Sigma/|H|-\tfrac12\gg2^j\log k/(j+1)^2.
\end{equation}
Take $V$ from \eqref{eq:ternary-subgroup} for $A_i$. For $l\in J$, $U=S_i\cap S_l$, Theorems~\ref{thm:tri} (with $X=A_l$, $Y=U$, $Z=V=-V$) and~\ref{thm:plu} give
\begin{equation}\label{eq:ternary-tri}
|A_l+V|\le\frac{|A_l-U||U+V|}{|U|}\le\frac{K_l^3|A_l|\cdot K_i^6|A_i|}{K_i|A_i|/(2k)}\le CkK^8|A_l|,
\end{equation}
using $A_l-U\subseteq A_l-2A_l$, $U+V\subseteq4A_i-2A_i$. So $T=\bigcup_J(A_l+V)$ has density $\le CkK^8\rho=O(k^{-3})$ in both sub-cases ($K\le2k$, $\rho\le k^{-12}$; or $K\le k^{1/4}$, $\rho\le2(10k)^{-6}$), and consists of $t\le CkK^8\rho M/|V|\le2Ck^2K^8\exp(C_1(1+\log2K)^{C_1})$ cosets of $V$, as $|A_i|\ge\rho M/(2k)$. By Lemmas~\ref{lem:ternary-cover} and~\ref{lem:avoid} (applied to the union of the $W$-cosets meeting $T$), a $W$-coset disjoint from all $A_l$, $l\in J$, has $H$-density $\le\lambda\rho$, at codimension $O(\log k+(1+j+\log\log k)^{C_1})=O(m)$ by \eqref{eq:ternary-batch}.

\emph{Total.} Steps (a),(c) cost $O(k)$ in total. If there are $q$ steps (b), the density before the last exceeds $k^{-12}$ and is $\le\lambda^k(1-ck^{-3/4})^{q-1}$, so $q=O(k^{3/4}\log k)$ and their cost is $O(k^{3/4}\log^{C_2+1}k)=O(k)$. Each step removes a nonempty colour, so we end with $\rho=0$.
\end{proof}
\begin{remark}[Sharpness]\label{rem:ternary-sharp}
Take $k$ blocks of $b\ge1$ coordinates; let $R$ be the vectors with all blocks nonzero and colour any other vector by its first zero block. Midpoints of two points of colour $i$ have zero $i$th block. The coloured fraction is at most $k3^{-b}$, which is as small as we please. An affine subspace in $R$ projects in each block to an affine subspace missing $0$, of dimension at most $b-1$. Its dimension is at most the sum of those $k$ dimensions, hence its codimension is at least $k$.
\end{remark}

\subsection{Proof of the ternary bounds}
Write $\Lambda=\log(2k)$, $\tau=(10k)^{-6}$, $\lambda=1+\frac1{100k}$, and put $E=4$ as in Proposition~\ref{prop:ap}.

\begin{proof}[Proof of the linear bound in Theorem~\ref{thm:D}]
Choose $B$ as at the end of the proof and then choose $k_0$ sufficiently large. For $k<k_0$ the claim follows from Lemma~\ref{lem:crude}. Assume $k\ge k_0$ and write $\rho_0\le\Lambda^{-B}$ for the initial coloured fraction. We restrict repeatedly until $\rho\le\tau$ and then apply Lemma~\ref{lem:ternary-sparse}. Each restriction is of one of two kinds:
\begin{itemize}
\item[(R)] \emph{removal}: at least $m\ge1$ nonempty colours disappear, the codimension is $O(m)$ and $\rho'\le\lambda\rho$;
\item[(D)] \emph{decrease}: the codimension is $c\le C\Lambda^{E}$ and $\rho'\le\rho(1-\delta)$ with $\delta\ge c_*c\Lambda/k$.
\end{itemize}
\emph{Accounting.} Removals cost $O(k)$ in total and there are at most $k$ of them, so $\rho\le\lambda^k\Lambda^{-B}\le2\Lambda^{-B}$ throughout. A decrease costs $c\le k\delta/(c_*\Lambda)\le\frac{k}{c_*\Lambda}\log(\rho/\rho')$. Over all decreases except the one (if any) that brings $\rho$ to $\tau$ or below, $\sum\log(\rho/\rho')\le\log(\rho_0/\tau)+k\log\lambda=O(\Lambda)$, so these cost $O(k)$; the exceptional one costs $C\Lambda^E=O(k)$. The process terminates, since each step is a removal or decreases $\rho$ by a factor bounded away from $1$. It remains to show that whenever $\tau<\rho\le2\Lambda^{-B}$ a restriction of kind (R) or (D) exists.

\emph{Step 0: a very large colour.} If some colour has $a>\rho\Lambda^2/k$, \cite[Lemma~1]{mid} gives a hyperplane with $R$-density $\ge(1-\rho)(1+a/2)$, so $\rho'\le\rho-(1-\rho)a/2$: a decrease with $c=1$, $\delta\ge\Lambda^2/(4k)$. Henceforth every large colour satisfies
\begin{equation}\label{eq:sizes}
 \rho/(2k)\le a\le\rho\Lambda^2/k,\qquad\text{so}\quad\log(2/a)=O(\Lambda)\ \text{as }\rho>\tau .
\end{equation}
Put $\mathcal L=\Lambda^{E+2}$.

\emph{Step 1: a large colour $A$ of small energy, $E(A)\le|A|^3/\mathcal L$.} Let $F=\mu_A*\mu_A*\one_H$, so $F(t)$ is the probability that $t-x-y\in H$ for independent uniform $x,y\in A$, and $F(0)=1$ by \eqref{eq:ternary-sums}. Proposition~\ref{prop:ap} with $\Psi=H$ gives $V$ of codimension $O(\log^E(2/a))=O(\Lambda^E)$ with $F\ge7/8$ on $V$. Averaging over $v\in V$: if $g(x,y)$ denotes the $H$-density of the coset $-x-y+V$, then $\av_{x,y\in A}g\ge7/8$, hence $g(x,y)\ge1/2$ for at least $\frac34|A|^2$ pairs. Let $U$ be the union of the $V$-cosets of $H$-density $\ge1/2$ and $u=|U|/M$. The number of pairs with $x+y\in-U$ is at most $(|U|E(A))^{1/2}$ by Cauchy--Schwarz, so
\[
 |U|\ge\tfrac9{16}|A|^4/E(A)\ge\tfrac9{16}\mathcal L|A| .
\]
Also $u/2\le\rho\le1/4$, so $u\le1/2$, and by Lemma~\ref{lem:avoid} some $V$-coset outside $U$ has $H$-density $\le(\rho-u/2)/(1-u)\le\rho-u/4$ (using $\rho\le1/4$). This is a decrease with $c=O(\Lambda^E)$ and $\delta\ge u/(4\rho)\ge\frac9{64}a\mathcal L/\rho\ge\Lambda^{E+2}/(16k)$.

\emph{Step 2: large energy forces small doubling.} Let $A$ be a large colour with $E(A)>|A|^3/\mathcal L$. Theorem~\ref{thm:bsg} gives $A'\subseteq A$ with $|A'|\ge\mathcal L^{-C_G}|A|$, $|A'+A'|\le\mathcal L^{C_G}|A'|$, and Theorem~\ref{thm:ggmt} a subspace $V$, $|V|\le|A'|$, finitely many cosets of which cover $A'$; a most popular coset $z+V$ has $|A'\cap(z+V)|\ge(2\mathcal L^{C_G})^{-C_M}|A'|$. Hence, for an absolute $C_3$ (depending on $E$),
\[
 v:=|V|/M\ge a\Lambda^{-C_3},\qquad\beta:=\den_{z+V}A\ge\Lambda^{-C_3},\qquad\operatorname{codim}V=O(\Lambda)
\]
by \eqref{eq:sizes}. For every $x\in A$ the set $-x-(A\cap(z+V))$ lies in $H$ by \eqref{eq:ternary-sums}; so $H$ has density $\ge\beta$ on every coset in $\Omega=-A-z+V$, of density $s=|A+V|/M$. Take $B\ge C_3+2$; then $\rho\le2\Lambda^{-B}\le\beta/2$, so $s\le\rho/\beta\le1/2$ and some $V$-coset outside $\Omega$ has $H$-density $\le(\rho-s\beta)/(1-s)\le\rho-s\beta/2$. If $s\beta\ge\rho\Lambda^2/k$ this is a decrease with $c=O(\Lambda)$, $\delta\ge\Lambda^2/(2k)$. Otherwise $A$ meets $s/v$ cosets of $V$, $A+A$ lies in at most $(s/v)^2$ cosets, and by \eqref{eq:sizes}
\[
 \frac{|A+A|}{|A|}\le\frac{s^2}{va}\le\frac{(\rho\Lambda^2/(k\beta))^2}{a^2\Lambda^{-C_3}}\le4\Lambda^{4+3C_3}\le\Lambda^{D},\qquad D:=5+3C_3 .
\]
So we may assume that every large colour has $K_i=|A_i+A_i|/|A_i|\le\Lambda^D$.

\emph{An averaging observation.} Let $T$ be a union of cosets of a subspace of codimension $O(\Lambda)$, of density $0<u\le\Lambda^{-3}$. If the $H$-density of $G\setminus T$ exceeds $\lambda\rho$, then that of $T$ is less than $\rho(1-\frac{1-u}{100ku})$, and some coset in $T$ gives a decrease with $c=O(\Lambda)$, $\delta\ge\Lambda^3/(200k)$. Otherwise the $H$-density of $G\setminus T$ is at most $\lambda\rho$.

\emph{Step 3: a large colour with $K_i\le c_0\log k$,} where $3^{C_0c_0\log k}\le k^{1/4}$. Its affine span $F$ has density between $a_i$ and $k^{1/4}a_i\le\Lambda^{-3}$ \cite{ezl}, hence codimension $O(\Lambda)$ by \eqref{eq:sizes}. Apply the observation with $T=F$: either we have a decrease, or, by Lemma~\ref{lem:avoid}, a hyperplane missing $A_i$ with $H$-density $\le\lambda\rho$, a removal with $m=1$.

\emph{Step 4: all large colours have $c_0\log k<K_i\le\Lambda^D$.} The dyadic overlap count of step (c) in Lemma~\ref{lem:ternary-sparse}, from the choice of the bin $I$ to \eqref{eq:ternary-batch}, uses only that large colours cover half of $H$, that $S_i\subseteq-H$ and that $K_i>c_0\log k$; it gives a seed $A_i$ with $K\le K_i<2K$ and a set $J$ of $m\ge c\Lambda$ large indices $l$ with $K\le K_l<2K$, $|S_i\cap S_l|\ge|S_i|/(2k)$. Shrink $J$ so that $c\Lambda\le|J|\le\Lambda$. For the seed subspace $V$ of \eqref{eq:ternary-subgroup}, $\operatorname{codim}V\le\log_3(1/a_i)+C_1(1+\log2K)^{C_1}=O(\Lambda)$, as $K\le\Lambda^D$. By \eqref{eq:ternary-tri}, $|A_l+V|\le CkK^8|A_l|$ for $l\in J$, so by \eqref{eq:sizes} $T=\bigcup_{l\in J}(A_l+V)$ has density
\[
 u\le\Lambda\cdot Ck\Lambda^{8D}\cdot\rho\Lambda^2/k\le2C\Lambda^{8D+3-B}\le\Lambda^{-3}
\]
if $B\ge8D+7$ and $k_0$ is large. By the observation, either we have a decrease, or (Lemma~\ref{lem:avoid}) a $V$-coset disjoint from $T$ with $H$-density $\le\lambda\rho$: a removal of $|J|\ge c\Lambda$ nonempty colours at codimension $O(\Lambda)$.

With $B=\max\{C_3+2,\,8D+7\}$ one of Steps 0--4 always applies.
\end{proof}
\begin{proof}[Proof of the general bound in Theorem~\ref{thm:D}]
While $\rho>(\log(2k))^{-B}$, choose a colour of density at least $\rho/k$. By \cite[Lemma~1]{mid} some hyperplane has $R$-density at least $(1-\rho)(1+\rho/(2k))$. Since $1-\rho\ge1/10$, this multiplies the coloured fraction by at most $1-1/(20k)$. After $O(k\log\log(3k))$ such restrictions the linear bound applies.
\end{proof}

\begin{remark}[Why not $O(k)$ at density $1/10$?]\label{rem:obstruction}
The factor $\log\log(3k)$ comes from reducing the coloured fraction from $9/10$ to $(\log(2k))^{-B}$. In Step~2 the structured subset of a colour guarantees $H$-density only $\beta=\Lambda^{-O(1)}$ on the cosets of $\Omega$. When $\rho\ge\beta$, this gives neither a density decrement on the complement nor a useful upper bound on $|A+V|$. Step~4 likewise uses the smallness of $\rho$ to bound the density of the cosets to be avoided. A linear bound holds at any coloured fraction $\rho<1$, when every colour is an affine subspace: by Lemma~\ref{lem:avoid} a hyperplane missing a nonempty colour $F$ has $H$-density at most $(\rho-f)/(1-f)\le\rho$, where $f$ is the density of $F$, and the restricted colours are again affine subspaces, so $k$ hyperplanes suffice.
\end{remark}
\section{Use of AI}
This work is a result of conversations with AI about author's previous work. The document is written and checked by AI.

\end{document}